\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\title{When multiplicity bounds make surjective labeling hard}
\author{}
\date{}
\DeclareMathOperator{\MaxCut}{MaxCut}
\begin{document}
\makeatletter
{\centering
  {\Large \@title\par}
}
\makeatother
\medskip

In valued constraint satisfaction, Matl and \v{Z}ivn\'{y}~\cite[Theorem~32]{mz} proved that on two labels, surjective tractability is equivalent to tractability under every fixed system of label-count lower bounds. In~\S6 they asked whether this holds on larger domains.

A labeling $\phi$ assigns a label to each variable in a finite set $V$. Under a binary cost $f$, each constraint on $(u,v)$ of nonnegative rational weight $w$ adds $w\,f(\phi(u),\phi(v))$ to the cost. A surjective labeling uses every label.

\textbf{Theorem.} There is a symmetric binary cost $f\colon\{0,\ldots,9\}^2\to\{0,1\}$ with zero diagonal and connected zero-cost graph for which minimum-cost surjective labeling is solvable in polynomial time. For the same $f$, impose lower bounds of six on $0,1,2,3$, two on $6$, and one elsewhere. Deciding whether some feasible labeling costs at most a rational $K$ is NP-complete.

This answers their question negatively if $\mathrm P\ne\mathrm{NP}$. Write $H$ for the graph joining labels $i,j$ when $f(i,j)=0$, including all loops. Dropping self-pairs and summing weights on unordered pairs $uv$ gives a simple weighted graph on $V$. Symmetry and the zero diagonal preserve labeling costs. A labeling respects an edge when its endpoint labels are adjacent in $H$.

Among $0,\ldots,4$, only $\{0,1\}$ and $\{2,3\}$ are nonadjacent in $H$. For $|V|\ge 10$, some optimal surjection uses $1$ at most three times and $5,\ldots,9$ once each, so guessing those vertices and representatives at $0,2,3,4$ leaves the rest in $\{0,2,3,4\}$ and reduces $\{2,3\}$ to a minimum cut. The higher bounds force at least six vertices at $1$ and pin added vertices so $\{0,1\}$ and $\{2,3\}$ encode Max Cut.

\paragraph{Ordinary surjectivity.} The table defines $f$ by listing the nonneighbors $I_i=\{j\mid f(i,j)=1\}$ in $H$ and replacements $R_i$ for each label $i$. Since $i\notin I_i$, $j\in I_i$ is symmetric, and $0$ reaches its only nonneighbor $1$ via $2$, $f$ is symmetric with $f(i,i)=0$ and $H$ is connected. Column $B_i$ lists the old labels $j$ for which some pair in $R_i\times R_j$ is a nonedge of $H$. For example, the nonneighbors of the labels in $R_1$ form $\{1,2,4,7\}$, met only by $R_0,R_7,R_8,R_9$. Since $B_i\subseteq I_i$ in every row, replacing all labels simultaneously, with independent choices at each vertex, preserves every respected edge.

\begin{center}
\begin{tabular}{@{}clll@{\qquad}clll@{}}
\toprule
$i$ & $I_i$ & $R_i$ & $B_i$ & $i$ & $I_i$ & $R_i$ & $B_i$\\
\midrule
0 & $\{1\}$ & $\{4\}$ & $\{1\}$ & 5 & $\{2,4,7\}$ & $\{0\}$ & $\{7\}$\\
1 & $\{0,6,7,8,9\}$ & $\{5,6,8,9\}$ & $\{0,7,8,9\}$ & 6 & $\{1,4,7\}$ & $\{0\}$ & $\{7\}$\\
2 & $\{3,5,8,9\}$ & $\{3\}$ & $\{8,9\}$ & 7 & $\{1,3,5,6,8\}$ & $\{1\}$ & $\{1,3,5,6,8\}$\\
3 & $\{2,7\}$ & $\{0\}$ & $\{7\}$ & 8 & $\{1,2,4,7\}$ & $\{7\}$ & $\{1,2,4,7\}$\\
4 & $\{5,6,8,9\}$ & $\{3\}$ & $\{8,9\}$ & 9 & $\{1,2,4\}$ & $\{2\}$ & $\{1,2,4\}$\\
\bottomrule
\end{tabular}
\end{center}
In an optimal surjection, keep one vertex at each of $5,\ldots,9$ and move surplus at $5$ to $3$ and at $6,\ldots,9$ to $0$. Since $I_3\subseteq I_5$ and $I_0\subseteq I_j$ for $6\le j\le 9$, moving vertices one by one enlarges closed neighborhoods. If $1$ occurs at least four times, split its vertices across all four labels in $R_1$ and send every other label to its unique replacement. All ten labels stay covered and only the singleton at $7$ becomes $1$, so repeating the surplus moves leaves one to three vertices at $1$ and one at each of $5,\ldots,9$.

For $n=|V|<10$, report infeasibility. Otherwise guess one to three vertices at $1$, singletons at $5,\ldots,9$, and one representative each at $0,2,3,4$, fixing $10$ to $12$ vertices in $O(n^{12})$ branches and leaving free vertices in $\{0,2,3,4\}$. Two fixed endpoints give constant cost, one gives unary costs, and only $\{2,3\}$ conflicts between free vertices.

At each free $u$, merge $0,4$ into a cheaper $m_u\in\{0,4\}$ and encode $2,m_u,3$ as $(x_u,y_u)=(0,0),(1,0),(1,1)$. In an $s$-$t$ cut with bit $1$ on the $s$-side, arcs $y_u\to x_v$ and $y_v\to x_u$ of capacity $w$ charge $w$ exactly on $\{2,3\}$ for each free edge $uv$ of weight $w$. A unary cost $(\alpha,\beta,\gamma)$ on $2,m_u,3$ equals $\alpha+(\beta-\alpha)x_u+(\gamma-\beta)y_u$, matched up to a constant on each bit $z$ of coefficient $\delta$ by $z\to t$ of capacity $\delta$ when $\delta>0$ and $s\to z$ of capacity $-\delta$ when $\delta<0$. Arcs $y_u\to x_u$ of capacity $1$ plus the preceding capacity sum enforce $y_u\le x_u$. Capacities have polynomial bit length, and the cheapest decoded labeling over all branches finds a minimum-cost surjection in polynomial time.

\paragraph{Fixed lower bounds.} Reducing from classical Max Cut~\cite{gjs} on a simple $m$-edge graph $G$ of optimum $\MaxCut(G)$, add twelve isolates to get $F$. Each $u\in V(F)$ gets a path $p_u q_u r_u$. Its middle label records the shore of $u$. We shall realize the two shores by the triples $(2,0,2)$ and $(0,3,1)$ in path order. Write $P,Q,R$ for the sets of $p_u,q_u,r_u$, respectively.

Add vertices $h,a,b,t$ and $C=\{c_1,\ldots,c_5\}$. Join $h$ to every other vertex outside $C$, $Q$ to $C$, $P$ to $b,c_1,c_2$, and $R$ to $a,b$. Also join $b$ to $a,c_1,c_2$ and $a$ to $c_3$. Give these edges and all path edges weight $4m+1$ and call them protected. At each $u$, give $aq_u,r_uc_1,r_uc_3$ weight $\deg_F(u)$. For each $uv\in E(F)$ add unit edges $p_ur_v$ and $p_vr_u$. Dropping weight-$0$ pairs leaves a simple graph with integer weights at most $4m+1$.

Consider a feasible labeling respecting all protected edges. Since $|C|=5$ while $0,1,2,3$ each have quota six, each occurs outside $C$, so by reflexivity $\phi(h)$ sees $0,1,2,3$ and equals $4$. Its nonneighbors $I_4=\{5,6,8,9\}$ lie in $C$, whose five vertices must carry $\{5,6,6,8,9\}$. Every $q_u$ sees $h$ and $C$, giving $\phi(Q)\subseteq\{0,3\}$. Outside $P\cup R$, only $a,b,t$ could take $1$ or $2$, whereas each has quota six, so $1,2\in\phi(P\cup R)$. Every $p_u$ sees $c_1,c_2$, while $1$ sees only the single $5$ on $C$, so $1\notin\phi(P)$ and $1\in\phi(R)$.

Vertex $b$ sees $h$ and $P\cup R$, giving $\phi(b)\in\{1,2,4\}$, where only $2$ sees two entries of $\{5,6,6,8,9\}$, forcing $\phi(b)=2$ and $\phi(c_1)=\phi(c_2)=6$. Vertex $a$ sees $h,b$, and $R$, so $\phi(a)\in\{1,2,4\}$, and edge $ac_3$ into $\{5,8,9\}$ forces $\phi(a)=1$ and $\phi(c_3)=5$. Edges to $h,b,c_1$ and $h,a,b$ then give $\phi(p_u)\in\{0,2\}$ and $\phi(r_u)\in\{1,2,4\}$.

The labels $\phi(q_u)\in\{0,3\}$ define a cut of $G$, and $E(F)=E(G)$. Split each degree weight into one unit per incident edge, and on each $uv\in E(F)$ charge endpoint $u$ for its units on $aq_u,r_uc_1,r_uc_3$ and edge $p_vr_u$, partitioning all non-protected weight. Since each of $1,2,4$ misses $5$ or $6$, endpoint $u$ pays at least $1$ on $r_uc_1,r_uc_3$, plus $1$ on $aq_u$ when $\phi(q_u)=0$. Thus a crossing edge costs at least $3$, and an edge with $\phi(q_u)=\phi(q_v)=0$ costs at least $4$. When $\phi(q_u)=\phi(q_v)=3$, the path edges forbid $2$, forcing $\phi(p_u)=\phi(p_v)=0$ and $\phi(r_u),\phi(r_v)\in\{1,4\}$. At endpoint $u$, edges $p_vr_u,r_uc_3,r_uc_1$ then meet labels $0,5,6$, and both $1$ and $4$ miss two of them, so each endpoint pays $2$ and $uv$ costs $4$. A labeling whose cut has size $s$ therefore incurs cost at least $3s+4(m-s)=4m-s\ge 4m-\MaxCut(G)$.

Extend a maximum cut of $G$ with six added isolates on each shore. Use the two shore triples, put $(4,1,2,7)$ on $(h,a,b,t)$ and $(6,6,5,8,9)$ on $(c_1,\ldots,c_5)$. The isolates supply at least six vertices at each of $0,1,2,3$, and all quotas and protected edges hold. Per incident edge, each $r_u$ pays one unit to $c_1,c_3$ and $aq_u$ pays one unit on $(2,0,2)$ only, while $p_ur_v$ and $p_vr_u$ fail only between two $(0,3,1)$ paths. Hence edges cost $3$ across shores and $4$ within a shore, attaining $4m-\MaxCut(G)\le 4m$. Every optimal labeling respects the protected edges, matching the lower bound. A Max Cut threshold $k$ thus maps to $4m-k$, and a labeling certifies any rational cost bound in polynomial time.\hfill$\square$


\begin{thebibliography}{2}\small\setlength{\itemsep}{1pt}
\bibitem{gjs} M. R. Garey, D. S. Johnson, and L. Stockmeyer. Some simplified NP-complete graph problems. \emph{Theor. Comput. Sci.} 1 (1976), 237--267, Theorems 1.1--1.2. \href{https://doi.org/10.1016/0304-3975(76)90059-1}{DOI}.
\bibitem{mz} G. Matl and S. \v{Z}ivn\'{y}. Using a min-cut generalisation to go beyond Boolean surjective VCSPs. \emph{Algorithmica} 82 (2020), 3492--3520, Theorem 32 and \S6. \href{https://doi.org/10.1007/s00453-020-00735-1}{DOI}.
\end{thebibliography}
\end{document}